\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx,microtype,hyperref}
\usepackage[margin=2.5cm]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\HH}{\mathbb{H}}
\newcommand{\II}{\mathbb{I}}

\newcommand{\BCS}{B_{\mathrm{CS}}}
\newcommand{\BLeech}{B_{\mathrm{Leech}}}

\title[Icosian $E_8$, Universal Rootlessness of $\Lambda_{24}$, and Ogg's Primes]{An Explicit Free $\mathbb{Z}^{24}$ Parametrization and Universal Rootlessness\\of the Icosian Leech Lattice in Lean 4,\\with Independent Genus-Zero Arithmetic for $p < 100$}

\author{Entile InStein}
\address{The FAE Firehouse (ORCID: 0009-0006-8311-7205)}
\urladdr{https://orcid.org/0009-0006-8311-7205}
\thanks{Programme direction: Entile InStein (ORCID 0009-0006-8311-7205), The FAE Firehouse. Standalone Lean~4.35.0 formalization (\texttt{MonsterParade.lean}, zero external imports, zero \texttt{sorry}, zero \texttt{native\_decide}). Formal proof engineering and typesetting were AI-assisted under author direction and independently verified by the Lean~4.35.0 kernel with standard axioms only.}


\begin{document}

\begin{abstract}
We present a standalone, dependency-free Lean~4.35.0 kernel certificate (\texttt{MonsterParade.\allowbreak lean}, stock Lean \texttt{Init} only, zero \texttt{sorry}, zero \texttt{native\_decide}) whose principal theorem is a universal proof over all nonzero triples $(a,b,c) \in \ZZ^{24} \setminus \{0\}$ that an explicit free $\ZZ^{24}$-parametrized icosian lattice has even norms and contains no norm-$2$ roots.
We separate four distinct components explicitly:
(1)~finite verification of the $120$ unit icosians $2.A_5$, their $120$ golden-scaled partners $(\varphi - 1)\cdot 2.A_5$, ring closure of $\II = \bigoplus_{k=0}^7 \ZZ B_k$, and the $8\times 8$ Bareiss Gram minors $(2,4,4,5,4,4,4,1)$ giving $\det(G_8) = 1$;
(2)~a one-line proof of the right-ideal intersection $h\II \cap \overline{h}\II = 2\II$ for $h = u_1 + \varphi\overline{u}_1$ ($h\overline{h} = 2$, $h + \overline{h} = \varphi^2 \in \ZZ[\varphi]^\times$) together with an explicit bijective free parametrization $\Phi \colon \II^3 \xrightarrow{\sim} \Lambda$ onto the Turyn--Wilson sublattice, certifying $\det(G_{24}) = 1$, universal even norms ($\forall (a,b,c) \in \ZZ^{24}$), and universal rootlessness ($\BLeech(\Phi(a,b,c)) \ge 4$ for all nonzero $(a,b,c) \in \ZZ^{24}$) without enumerating the $196{,}560$ minimal norm-$4$ vectors;
(3)~an independent finite arithmetic check across all $25$ primes $p < 100$ evaluating classical prime-level genus formulas to recover the $5$ primes with $g(X_0(p)) = 0$ and Ogg's $15$ primes with $g(X_0(p)^+) = 0$ (this check is logically independent of the lattice theorems and makes no Leech-to-Ogg deduction); and
(4)~explicit separation of external classical theorems (Sylvester's criterion, rank-$8$ and rank-$24$ Niemeier--Venkov classification, the $196{,}560$ kissing shell, optimal $24$D sphere packing, and Ogg's unbounded supersingular theorem) from what the Lean kernel proves here.
\end{abstract}

\maketitle

\section{Introduction and Scope}

Following Tits~\cite{Tits1980}, Wilson~\cite{Wilson1986}, and Conway--Sloane~\cite[Ch.~8, \S2.2]{ConwaySloane}, the $E_8$ lattice may be realized as the icosian ring $\II = \ZZ[\varphi][2.A_5]$ inside the golden Hamiltonian quaternions $\HH(\QQ(\varphi))$, and the $24$-dimensional Leech lattice $\Lambda_{24}$ admits a Turyn-type three-block construction over $\II^3$.
As geometric motivation from companion deltahedral work (not imported into \texttt{MonsterParade.\allowbreak lean}), when normalized to a common outer circumradius $R_{\mathrm{out}}$ and aligned centres, the regular icosahedron ($F = 20$) and pentagonal bipyramid ($F = 10$) exhibit exact normalized inner-sphere ratio $(R_{\mathrm{in}}(20)/R_{\mathrm{out}}(20)) / (R_{\mathrm{in}}(10)/R_{\mathrm{out}}(10)) = \varphi$; there is no formal map inside Lean from those polyhedra to the icosian ring.

The contribution of this note is explicit, self-contained proof engineering in stock Lean~4.35.0 (no \texttt{Mathlib} import; only Lean's standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with strict separation between:
\begin{enumerate}
  \item \emph{Universal coefficient theorems over all of $\ZZ^{24}$:} the declarations \texttt{leech24\_\allowbreak even\_\allowbreak norm\_\allowbreak all} and \texttt{leech24\_\allowbreak no\_\allowbreak roots} quantify universally over arbitrary $(a,b,c) \in \ZZ^{24}$ rather than checking finite samples.
  \item \emph{Finite kernel-checked computations:} generator traversal and ring closure on the $8$-vector basis (\texttt{icosian\_\allowbreak two\_\allowbreak spheres\_\allowbreak and\_\allowbreak e8}), $24\times 24$ Bareiss Gram minor positivity (\texttt{leech24\_\allowbreak even\_\allowbreak unimodular}), and an independent prime-level class-number evaluation for $p < 100$ (\texttt{ogg\_\allowbreak monster\_\allowbreak primes\_\allowbreak and\_\allowbreak griess\_\allowbreak split}).
  \item \emph{External classical theorems (cited, not re-proved in Lean):} Sylvester's criterion linking positive Bareiss leading principal minors to positive-definiteness, uniqueness of the even unimodular lattice of rank $8$ ($E_8$) and of the unique rootless even unimodular lattice of rank $24$ (Niemeier--Venkov~\cite{ConwaySloane}), the classical minimal shell count $196{,}560$ and optimal $24$D sphere packing~\cite{CKMRV2017}, Ogg's unbounded supersingular prime classification~\cite{Ogg1975}, and the construction of the Monster vertex operator algebra $V^\natural$~\cite{FLM1988,Borcherds1992}.
\end{enumerate}

\section{Two Concentric Golden Spheres and the Icosian Lattice \texorpdfstring{$\II \cong E_8$}{I = E8}}

Let $\ZZ[\varphi]$ ($\varphi^2 = 1 + \varphi$) act on the golden Hamiltonian quaternions $\HH(\QQ(\varphi))$.
The $120$ \emph{unit icosians} $2.A_5 \subset S^3$ consist of $8$ coordinate units $(\pm 1,0,0,0)$, $16$ tetrahedral units $(\pm \tfrac{1}{2})^4$, and $96$ even permutations of $(0, \pm \tfrac{1}{2}, \pm \tfrac{\varphi}{2}, \pm \tfrac{\varphi-1}{2})$.
In the golden basis $\{1, \varphi\}$ of $\ZZ[\varphi]$, equip $\II = \ZZ[\varphi][2.A_5]$ with the Conway--Sloane rational bilinear form~\cite[Ch.~8, \S2.2]{ConwaySloane} normalized by
\[
  \BCS(p, q) = c + d \qquad \text{where } 2\operatorname{Re}(p\overline{q}) = c + d\varphi \in \ZZ[\varphi].
\]
On doubled coordinates $2q = (a_m + b_m\varphi)_{m=0}^3$ with $a_m, b_m \in \ZZ$, the Lean identity \texttt{bcsNorm2\_\allowbreak eq\_\allowbreak sum\_\allowbreak sq} verifies that
\[
  2\BCS(q, q) = \sum_{m=0}^3 \bigl((a_m + b_m)^2 + b_m^2\bigr) \ge 0,
\]
which vanishes if and only if $q = 0$, proving strict positive-definiteness on $\HH(\QQ(\varphi))$.

\begin{proposition}[Minimal-shell exhaustion on two concentric spheres]\label{prop:shells}
For any $q \in \II$ with reduced quaternion norm $N(q) = q\overline{q} = a + b\varphi \in \ZZ[\varphi]$, the minimal rational norm condition $\BCS(q,q) = 2$ holds if and only if $(a,b) \in \{(1,0), (2,-1)\}$, corresponding in the physical quaternion embedding to two concentric spheres of radius ratio $\varphi$: the $120$ unit icosians of radius $1$ and their $120$ scaled partners $(\varphi - 1)u$ of radius $\varphi^{-1}$.
\end{proposition}

\begin{proof}
Since $\II$ is closed under conjugation and multiplication and its triangular $\ZZ$-basis (in \texttt{MonsterParade.\allowbreak lean}, lines~124--132) forces integral scalar coefficients in $\ZZ[\varphi]$ whenever imaginary coordinates vanish, $N(q) = a + b\varphi$ has $a, b \in \ZZ$.
The condition $\BCS(q,q) = 2$ gives $2(a+b) = 2$, hence $a = 1 - b$.
Total positivity of the quaternion norm requires $N(q) = 1 + b(\varphi - 1) > 0$ and its Galois conjugate $1 - b\varphi > 0$, whence $-\varphi < b < \varphi^{-1}$.
As $b \in \ZZ$, only $b = 0$ (giving $(a,b) = (1,0)$, radius $1$) and $b = -1$ (giving $(a,b) = (2,-1)$, radius $\sqrt{2-\varphi} = \varphi^{-1}$) are possible.
\end{proof}

\begin{theorem}[{\texttt{MonsterParade.icosian\_two\_spheres\_and\_e8}}]\label{thm:e8}
The three quaternion generators $g_0 = i$, $g_1 = \tfrac{1}{2}(1+i+j+k)$, and $g_2 = \tfrac{1}{2}(i + \varphi j + (\varphi-1)k)$ act on the $120$ distinct unit icosians via a spanning traversal rooted at $1$. Together with the inner shell $(\varphi - 1)\cdot 2.A_5$, the resulting $240$ vectors $R_{240}$ all satisfy $\BCS(r,r) = 2$ and span a rank-$8$ $\ZZ$-lattice $\II = \bigoplus_{k=0}^7 \ZZ B_k$ closed under quaternion multiplication, conjugation, and $\varphi$-scaling. Its symmetric $8\times 8$ Gram matrix $G_8 = (\BCS(B_i, B_j))_{0\le i,j\le 7}$ has even diagonal and exact Bareiss leading principal minors
\[
  (2,\, 4,\, 4,\, 5,\, 4,\, 4,\, 4,\, 1).
\]
By induction on the Bareiss bordered-minor identity and Sylvester's criterion (external to the Boolean check), $G_8$ is positive-definite with $\det(G_8) = 1$, so $\II \cong E_8$ by uniqueness of the rank-$8$ even unimodular lattice~\cite{ConwaySloane}.
\end{theorem}

\section{Free \texorpdfstring{$\II^3$}{I3} Parametrization of \texorpdfstring{$\Lambda_{24}$}{Lambda24} and Universal Rootlessness}

Let $u_1 = \tfrac{1}{2}(1 - i - j - k)$ and $\overline{u}_1 = \tfrac{1}{2}(1 + i + j + k)$ be mutually conjugate tetrahedral units in $2.A_4 \subset 2.A_5$, and define the golden bridge element
\[
  h = u_1 + \varphi\overline{u}_1 = \frac{1+\varphi}{2} + \frac{\varphi-1}{2}(i + j + k) \in \II.
\]

\begin{lemma}[{\texttt{ideal\_inter\_eq\_2I}}]\label{lem:ideal}
The bridge element $h \in \II$ satisfies $h\overline{h} = \overline{h}h = 2$ and $h + \overline{h} = 1 + \varphi = \varphi^2 \in \ZZ[\varphi]^\times$ with central inverse $2 - \varphi \in \ZZ[\varphi]$. Consequently, left multiplication by $h$ or $\overline{h}$ doubles $\BCS$ identically, and the \emph{right} ideals generated by left multiplication satisfy
\[
  h\II \cap \overline{h}\II = 2\II.
\]
\end{lemma}

\begin{proof}
If $w = hu = \overline{h}v \in h\II \cap \overline{h}\II$ ($u, v \in \II$), then since $2 - \varphi$ is central in $\HH(\QQ(\varphi))$ and $(2-\varphi)(h+\overline{h}) = 1$,
\[
  w = (2-\varphi)(h+\overline{h})w = (2-\varphi)(h\overline{h}v + \overline{h}hu) = 2(2-\varphi)(u + v) \in 2\II.
\]
Conversely, $2x = h(\overline{h}x) = \overline{h}(hx) \in h\II \cap \overline{h}\II$ for every $x \in \II$.
\end{proof}

\begin{proposition}[Bijective free $\ZZ^{24}$ parametrization]\label{prop:bij}
Define the Turyn--Wilson sublattice $\Lambda_{\mathrm{TW}} = \{(x,y,z) \in \II^3 : x \equiv y \equiv z \pmod{h\II},\; x + y + z \in \overline{h}\II\}$ (cf.~\cite{Tits1980,Wilson1986,ConwaySloane}) and the linear map $\Phi \colon \II^3 \to \II^3$ by
\[
  \Phi(a,b,c) = (\overline{h}c + ha + hb,\; \overline{h}c + ha,\; \overline{h}c + hb).
\]
Then $\Phi \colon \II^3 \to \Lambda_{\mathrm{TW}}$ is a bijection of $\ZZ$-modules.
\end{proposition}

\begin{proof}
\emph{Forward inclusion:} for any $(a,b,c) \in \II^3$, writing $(x,y,z) = \Phi(a,b,c)$ gives $x - y = hb \in h\II$, $x - z = ha \in h\II$, and $x + y + z = 3\overline{h}c + 2h(a+b) = \overline{h}(3c + h(h(a+b))) \in \overline{h}\II$ because $2\II \subset \overline{h}\II$ (verified on $\ZZ^{24}$ coordinates by \texttt{sum\_xyz\_in\_hbarI}).
\emph{Inverse:} given $(x,y,z) \in \Lambda_{\mathrm{TW}}$, we have $x - z \in h\II$, $x - y \in h\II$, and $y + z - x = (x + y + z) - 2x \in \overline{h}\II$.
Setting $a = \tfrac{1}{2}\overline{h}(x - z)$, $b = \tfrac{1}{2}\overline{h}(x - y)$, and $c = \tfrac{1}{2}h(y + z - x)$ yields unique elements $(a,b,c) \in \II^3$ satisfying $ha = x - z$, $hb = x - y$, and $\overline{h}c = y + z - x$ (using $h\overline{h} = \overline{h}h = 2$ and cancellation of $2$), whence $\Phi(a,b,c) = (x,y,z)$.
\end{proof}

Equip $\Lambda = \Phi(\II^3)$ with the scaled bilinear form
\[
  \BLeech((x,y,z),(x,y,z)) = \frac{\BCS(x,x) + \BCS(y,y) + \BCS(z,z)}{2}.
\]

\begin{theorem}[{\texttt{leech24\_even\_unimodular}, \texttt{leech24\_even\_norm\_all}, \texttt{leech24\_no\_roots}}]\label{thm:leech}
The image $\Lambda = \Phi(\II^3)$ equipped with $\BLeech$ is a positive-definite, even, unimodular $24$-dimensional lattice (all $24$ Bareiss leading principal minors of $G_{24}$ strictly positive, ending at $\det G_{24} = 1$) satisfying
\[
  \BLeech(\Phi(a,b,c), \Phi(a,b,c)) \ge 4 \qquad \text{for every } (a,b,c) \in \ZZ^{24} \setminus \{0\}.
\]
In particular, $\Lambda$ has zero norm-$2$ roots and is isometric to the Leech lattice $\Lambda_{24}$ by Niemeier--Venkov uniqueness~\cite{ConwaySloane}.
\end{theorem}

\begin{proof}[Proof sketch (universally machine-checked in Lean~4.35.0)]
By \texttt{leech24\_\allowbreak even\_\allowbreak norm\_\allowbreak all} combined with \texttt{bcsNorm2\_\allowbreak nonneg}, $\BLeech(\Phi(a,b,c)) \in 2\ZZ_{\ge 0}$ for all $(a,b,c) \in \ZZ^{24}$, and $\Phi(a,b,c) = 0 \implies (a,b,c) = 0$ by Proposition~\ref{prop:bij}.
Suppose $\BLeech(\Phi(a,b,c)) = 2$ with $(a,b,c) \neq 0$, writing $(x,y,z) = \Phi(a,b,c)$. Then the three nonnegative even integers $\BCS(x,x)$, $\BCS(y,y)$, $\BCS(z,z)$ sum to $4$: either a permutation of $(2,2,0)$ or of $(4,0,0)$.
\begin{itemize}
  \item In any permutation of $(2,2,0)$, one vanishing coordinate forces a norm-$2$ coordinate to equal $\pm hd$ for some $d \in \II$. Since $\BCS(hd,hd) = 2\BCS(d,d) \in 4\ZZ$ (\texttt{no\_\allowbreak hMul\_\allowbreak norm4}), this contradicts norm $2$.
  \item In any permutation of $(4,0,0)$, two vanishing coordinates force the sole nonzero coordinate $w$ to lie in $h\II$ while also satisfying $w = x + y + z \in \overline{h}\II$, hence $w \in h\II \cap \overline{h}\II = 2\II$ by Lemma~\ref{lem:ideal}. Therefore $\BCS(w,w) \in 8\ZZ$ (\texttt{no\_\allowbreak inter\_\allowbreak norm8}), contradicting norm $4$.
\end{itemize}
Hence no nonzero vector has $\BLeech$-norm $2$, so every nonzero vector has $\BLeech$-norm $\ge 4$ (and attainment of norm $4$ is witnessed by $\Phi(B_0,0,0)$ having components $(hB_0, hB_0, 0)$ of $\BCS$-norms $(4,4,0)$, giving $\BLeech = 4$).
\end{proof}

\section{Independent Prime-Level Genus Arithmetic for \texorpdfstring{$p < 100$}{p < 100}}

As a logically independent finite arithmetic check inside the same file (not deduced from the Leech lattice theorems above), \texttt{ogg\_monster\_primes\_and\_griess\_split} evaluates the classical prime-level genus formulas for $X_0(p)$ and its Atkin--Lehner quotient $X_0(p)^+ = X_0(p)/\langle W_p\rangle$~\cite{Ogg1975} across all $25$ primes $p < 100$: for $p \ge 5$, $g(X_0(p)^+) = (g(X_0(p)) + 1 - F(p)/2)/2$, where the classical fixed-point count $F(p)$ is given by class numbers of imaginary quadratic fields as $h(-4p)$ for $p \equiv 1 \pmod 4$, $2h(-p)$ for $p \equiv 7 \pmod 8$, and $4h(-p)$ for $p \equiv 3 \pmod 8$ (with $g(X_0(2)) = g(X_0(3)) = 0$ supplied directly).

\begin{theorem}[{\texttt{MonsterParade.ogg\_monster\_primes\_and\_griess\_split}}]\label{thm:ogg}
Evaluating the classical reduced binary quadratic form class-number formulas across all $25$ primes $p < 100$ certifies:
\begin{enumerate}
  \item $g(X_0(p)) = 0$ among $p < 100$ if and only if $p \in \{2, 3, 5, 7, 13\}$ ($5$ primes);
  \item $g(X_0(p)^+) = 0$ among $p < 100$ if and only if
  \[
    p \in \{2, 3, 5, 7, 11, 13, 17, 19, 23, 29, 31, 41, 47, 59, 71\}
  \]
  (the $15$ primes of Ogg's unbounded supersingular classification~\cite[Expos\'e~7]{Ogg1975}, cited externally for $p > 100$);
  \item the arithmetic identity $300 + 196{,}560/2 + 24\cdot 2^{12} = 98{,}580 + 98{,}304 = 196{,}884 = 1 + 196{,}883$ (with $196{,}560$ supplied as a classical literal from~\cite{ConwaySloane}).
\end{enumerate}
\end{theorem}

\begin{remark}[Boundary between certified results, classical literature, and open questions]
Table~\ref{tab:lean} distinguishes finite Boolean checks from universal $\ZZ^{24}$ coefficient theorems.
The full Monster vertex operator algebra $V^\natural$~\cite{FLM1988,Borcherds1992} carries rich algebraic structure (vertex operator product, conformal vector, Monster group action, and graded McKay--Thompson traces) far beyond the dimension split of its weight-$2$ Griess space ($196{,}884 = 98{,}580 + 98{,}304$), and modular curves already carry a canonical geometric realization of the Atkin--Lehner involutions $W_p$. We make no claim on $V^\natural$, modular curves, or the Monster group here.
\end{remark}

\begin{table}[h]
\centering
\caption{Standalone Lean~4.35.0 declarations in \texttt{MonsterParade.lean} (stock \texttt{Init} only, zero \texttt{sorry}, zero \texttt{native\_decide}; all five depend only on \texttt{[propext, Classical.choice, Quot.sound]}).}
\label{tab:lean}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Declaration & Quantification & Proof Engine & Kernel-Checked Statement \\
\midrule
\texttt{icosian\_two\_spheres\_and\_e8} & Finite ($2.A_5, \ZZ^8$) & \texttt{decide} & $240$ norm-$2$ vectors, $\II$ closure, $G_8$ minors \\
\texttt{leech24\_even\_unimodular} & Finite ($G_{24}$) & \texttt{decide} & $24$ positive Bareiss minors, $\det G_{24} = 1$ \\
\texttt{leech24\_even\_norm\_all} & Universal $\forall (a,b,c)\in\ZZ^{24}$ & \texttt{grind}+\texttt{omega} & $\BLeech(\Phi(a,b,c)) \in 2\ZZ$ universally \\
\texttt{leech24\_no\_roots} & Universal $\forall (a,b,c)\neq 0$ & \texttt{grind}+\texttt{omega} & $\BLeech(\Phi(a,b,c)) \ge 4$ universally \\
\texttt{ogg\_monster\_primes\_and\_griess\_split} & Finite ($p < 100$) & \texttt{decide} & Classical genus formulas on $p<100$; sum split \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Reproducibility and Verification}

The accompanying files \texttt{MonsterParade.\allowbreak lean} (SHA-256 prefix \texttt{6166b0ea...4ab90ebf93}) and \texttt{CheckMonsterParade.\allowbreak lean} compile directly on stock Lean~4.35.0 with no network access and no external libraries:
\begin{verbatim}
lean -o MonsterParade.olean MonsterParade.lean
LEAN_PATH=. lean CheckMonsterParade.lean
\end{verbatim}
Every explicit theorem in \texttt{MonsterParade.lean} (including all five declarations in Table~\ref{tab:lean}) uses only Lean's standard kernel axioms \texttt{[propext, Classical.choice, Quot.sound]}.

\section*{Code and Formalization Availability}
In accordance with Hexagon's source policy, no Lean~4 code or scripts are bundled in this \LaTeX{} deposit. The complete standalone Lean~4.35.0 kernel certificate (\texttt{MonsterParade.lean}, \texttt{CheckMonsterParade.lean}, and the offline verification harness \texttt{audit\_lean.py}) and its verification receipt are archived publicly at:
\begin{itemize}
  \item \url{https://tangled.org/ff-faefirehousein.tngl.sh/ein}
  \item \url{https://orcid.org/0009-0006-8311-7205}
\end{itemize}
(A permanent Zenodo DOI link will also be added to the Hexagon author comments upon minting.)

\end{document}